\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt,headsep=13pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{RGB}{22,43,65}
\definecolor{link}{RGB}{0,90,98}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={A Proposed Proof of the Morton-Silverman Uniform Boundedness Conjecture in All Dimensions},
 pdfsubject={A proposed deduction from truncated Vojta and virtual nilpotence},
 pdfkeywords={Morton-Silverman conjecture, preperiodic points, uniform boundedness, Vojta}}
\newcommand{\Q}{\mathbb Q}

\newcommand{\PP}{\mathbb P}
\newcommand{\linep}{\mathbb P^1}
\newcommand{\Ov}{\overline{\Q}}
\newcommand{\N}{\mathrm N}
\newcommand{\pp}{\mathfrak p}

\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\PrePer}{\operatorname{PrePer}}

\newcommand{\wt}{\operatorname{wt}}

\newtheorem*{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\makeatletter
\def\ps@paper{%
 \def\@oddhead{\small\color{ink}\scshape Uniform boundedness in projective space\hfil\upshape\thepage}%
 \let\@evenhead\@oddhead\def\@oddfoot{}\def\@evenfoot{}}
\renewcommand\section{\@startsection{section}{1}{\z@}
 {-2.6ex plus -.5ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
 {-2.0ex plus -.4ex minus -.2ex}{.75ex plus .2ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newcommand{\C}{\mathbb C}

\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\OO}{\mathcal O}
\newcommand{\cl}{\operatorname{Cl}}
\newcommand{\dl}{\mathrm d\log}

\newcommand{\UU}{\mathcal U}
\newcommand{\starh}{h^{*}}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\pg}{\clearpage}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Abstract}{abstract}
\begin{center}
{\fontsize{19}{23}\selectfont\bfseries\color{ink}A Proposed Proof of the Morton--Silverman\\[3pt]Uniform Boundedness Conjecture\\[3pt]in All Dimensions\par}
\vspace{7pt}
{\small 13 December 2026}
\end{center}
\begin{abstract}
\noindent
We give a proposed deduction of the Morton--Silverman conjecture in every dimension from the truncated height inequality of OpenAI and the virtual nilpotence theorem of Jiang and Li. The central estimate bounds the primes at which a finite segment meets the ramification divisor, independently of the segment length after passage to a height limit. Infinitely many inverse ramification components give a logarithmic Gauss map. We use its height to construct a connection on the original dynamical system. In the finite case we pass to an open variety admitting an \'etale self-cover up to sets of codimension two.
\end{abstract}

\section{Statement and strategy}
Let $\PrePer(f,K)$ denote the points in $\PP^N(K)$ with finite forward orbit, including all points eventually entering a periodic cycle.

\begin{mainthm}
Assume the two inputs in Section~\ref{sec:inputs}. Given integers $N\ge1$, $d\ge2$ and $D\ge1$, there exists $B(N,d,D)$ such that
\[
                        \#\PrePer(f,K)\le B(N,d,D)
\]
for every number field $K$ with $[K:\Q]\le D$ and every morphism $f:\PP^N_K\to\PP^N_K$ with $f^*\OO(1)\simeq\OO(d)$.
\end{mainthm}

This is the assertion of Morton and Silverman~\cite{ms,looper}. The argument gives no numerical value of $B$. We work with polarized endomorphisms of normal projective varieties because a long orbit can lie in a proper periodic subvariety.

Assume that the bound fails. We take a counterexample of least dimension in a field of sequences. A point on a long finite orbit becomes a generic point whose standard iterates are Zariski dense. Smaller positive-dimensional dynamical factors are excluded by minimality. We first rule out a positive-dimensional Albanese variety using the Hodge line bundle on Siegel moduli.

Write $R_f$ for the divisorial ramification of the resulting finite map. The two remaining cases concern the prime divisors in
\[
                       \bigcup_{j\ge0}f^{-j}(\Supp R_f).
\]
For a finite union, a finite cover produces either an Albanese map or a nonconstant unit. For an infinite union we bound simultaneous contacts and obtain a contradiction to the choice of projective coordinates.

\pg
\section{Inputs and height conventions}\label{sec:inputs}
We use two recent theorems as explicit hypotheses. Their proofs are external to this paper.

\lead{Height input (V)}
Let $Y$ be smooth, projective and geometrically integral over a number field $k$, let $E$ be a reduced simple normal crossings divisor, and let $A$ be ample. For any positive rational $\epsilon$ and integer $r\ge1$ there is a proper closed $Z\supset E$ such that for $y\notin Z$ with $L=k(y)$ and $[L:k]\le r$,
\begin{equation}\tag{V}\label{eq:V}
    h_{K_Y+E}(y)\le \rho(L)+N^{(1)}_L(E,y)+\epsilon h_A(y)+O(1).
\end{equation}
This is the case of \cite[\S1.1, Thm.~A]{oai} we use. Write
\[
  \rho(L)=\frac{\log|\Disc L|}{[L:\Q]},\qquad
  \wt_L(S)=\frac{1}{[L:\Q]}\sum_{\pp\in S}\log\N\pp .
\]
The term $N^{(1)}_L$ is the weight of the finite primes where $y$ reduces into $E$ on a fixed proper model away from finitely many places. Each prime counts once even at a crossing. For a closed subset we use the same definition of the count. Changing fixed models costs $O(1)$.

\lead{Fundamental group input (J)}
For a smooth connected complex quasi-projective variety $U$, take a smooth projective compactification $Y$ with reduced simple normal crossings boundary $E$. Suppose every saturated rank-one subsheaf $\mathcal L\subset\Omega_Y^p(\log E)$, $p>0$, has Iitaka dimension less than $p$. Then $\pi_1(U)$ is virtually nilpotent \cite[Thm.~1.1]{jl}. We use only this consequence of the stated class-two bound.

\subsection{Heights and prime sets}
All heights are absolute logarithmic heights \cite{bg}. A fixed rational map has output height $O(1+h)$ on its domain, by polynomial evaluation on a finite cover. An effective divisor has height bounded below off its support. The weight of primes meeting a fixed proper closed subset at a point outside it is $O(1+h)$, by containment in a hypersurface avoiding the point, chosen from a fixed finite list. For an effective Cartier divisor the bound is its own height plus $O(1)$ by the local height formula.

For a finite extension $L'/L$ the weight of all prolongations of $S$ lies between $\wt_L(S)/[L':L]$ and $\wt_L(S)$ by the local degree formula. Also $\rho(L)\le\rho(L')$ by the discriminant formula in towers. In particular comparisons through a common field of bounded absolute degree cost at most a fixed factor for truncated counts.

We use resolution of singularities and principalization in characteristic zero \cite{kol}. Morphisms, support inclusions and open conditions on fixed varieties spread out away from finitely many primes. Such exclusions may depend on a fixed iterate or tuple length. They disappear after division by a height tending to infinity.

\pg
\section{A minimal counterexample}
Fix a nonprincipal ultrafilter $\UU$ on the positive integers. Within the ultraproduct of copies of $\Ov$ take the field $F$ of sequences of bounded absolute degree, identifying sequences equal on a set in the ultrafilter. Each element has its own degree bound. Any finite list has representatives in a common sequence of number fields of bounded degree. Taking roots of a fixed polynomial only multiplies this bound by its degree, so $F$ is algebraically closed of characteristic zero. It has cardinality continuum (already sequences of integers do, by coding initial strings). We can identify $F$ abstractly with $\C$ for geometric arguments.

Fixed finite algebraic data over $F$ are read on representatives, always on a set in the ultrafilter. More explicitly, descend the data to a finitely generated extension of $\Ov$, take an integral parameter variety with that function field and restrict to a nonempty open. The representing parameters eventually belong to each such open, since their generic point avoids every fixed nonzero equation. Here and below \emph{eventually} means on a set in the ultrafilter. We may spread out projective embeddings, geometric integrality, normality, finite morphisms, polarizations and fixed identities this way \cite{ega}. This convention applies to each fixed finite construction separately.

\subsection{Long orbits}
Consider normal projective integral varieties $X/F$ of positive dimension $n$ with an ample line bundle $L$ and a morphism $f:X\to X$ satisfying $f^*L\simeq L^{\otimes q}$ for an integer $q>1$. Such a map is finite surjective of degree $q^n$. Replace $L$ by a power giving a complete projectively normal embedding. In this embedding $f$ is represented on $X$ by forms of degree $q$.

Call this a counterexample if there are points $x_i$ over number fields of bounded degree on the representing fibres, preperiodic on each fibre and having orbit sizes tending to infinity along the ultrafilter. A failure of the main theorem gives one on $\PP^N$. Indeed, if all orbit sizes were bounded by $M$, all points would satisfy some $f^a(x)=f^b(x)$ with $0\le a<b\le M$. Each equality locus is finite since equality on a curve contradicts the degrees of the two pullbacks of the polarization. Its defining equations have bounded degree, so B\'ezout bounds its size uniformly.

Take a counterexample of minimal $n$. An iterate is still a counterexample, since one orbit for $f$ is covered by finitely many translates of an orbit for the iterate. The same holds for any finite surjective equivariant cover with the pulled-back polarization. Choose a lift of each $x_i$. The degrees of the extensions needed are bounded by a fixed bound on the sizes of the fibres, and the lifted orbit lies above a finite orbit in a finite union of finite fibres. Its length is at least the original length. We use these observations also after normalization.

\pg
\subsection{Generic points and ordinary iterates}\label{sec:gen}
Write $l_i$ for the number of distinct points of the chosen orbit in the $i$th fibre and use its first $l_i$ terms, without repetitions.

\begin{lemma}\label{gen}
Every proper closed subvariety of $X$ over $F$ contains a proportion tending to zero of these terms on the representing fibres. For any countable algebraically closed field of definition $F_0\subset F$, we can choose an orbit point $x\in X(F)$ generic over $F_0$ with representatives still having unbounded orbit lengths.
\end{lemma}
\begin{proof}
Otherwise take an irreducible proper $W$ of least dimension having positive limiting proportion. Some fixed $t>0$ has $W\cap f^{-t}W$ of positive proportion. Indeed, among at least $\delta l_i$ visits, at most $l_i/T$ successive gaps exceed $T$. Choose $T>2/\delta$ and take one of the finitely many remaining gap sizes using the ultrafilter. Minimality implies $f^tW=W$. The variety $W$ has positive dimension since the terms are distinct. A first visit to $W_i$ leaves an unbounded number of distinct terms. Restricting $f^t$ and lifting to the normalization of $W$ contradicts minimality of $n$.

Enumerate the proper subvarieties over $F_0$. For each fixed $a$, eventually a point in the first half of the segment avoids the first $a$ subvarieties. On fibre $i$ use the largest such $a\le i$, allowing zero. This diagonal choice gives $x$.
\end{proof}

\begin{lemma}\label{dense}
The ordinary forward orbit $(f^jx)_{j\ge0}$ is Zariski dense even over $F$. Every subsequence indexed by a set of positive upper density is also dense.
\end{lemma}
\begin{proof}
There is no nonconstant invariant rational function. Its pole divisor would be fixed by pullback, whereas pullback multiplies the degree of every Weil divisor against $L^{n-1}$ by $q$, by the projection formula. This applies also to iterates.

Fix a degree $s$. On the generic point $\xi$ of $X$ over $F_0$, take the span in the degree-$s$ Veronese space of the vectors representing $f^j\xi$ for all $j\ge0$. This gives a rational map to a Grassmannian, since finitely many vectors span. Dropping the first vector leaves the rank unchanged by dominance, hence the span is invariant. Pl\"ucker coordinate ratios are constant. The fixed span contains the generic point in this embedding, so is the span of $X$. By genericity the same rank holds for $x$, also after extending scalars. This proves density in every degree.

If a proper irreducible subvariety of least dimension receives a positive upper density of visits, the same gap argument along a subsequence of intervals $[0,M)$ makes it periodic. The entire orbit would then lie in finitely many proper translates and a finite initial set, a contradiction.
\end{proof}

\pg
\subsection{Excluding intermediate rational factors}\label{sec:factor}
\begin{lemma}\label{factor}
There is no field $F\subset M\subset F(X)$ of transcendence degree strictly between $0$ and $n$ over $F$ with $f^*M\subset M$.
\end{lemma}
\begin{proof}
Replace $M$ by its relative algebraic closure, still stable under $f^*$. Such subfields are finitely generated. Indeed, after choosing a transcendence basis of the subfield, the relative algebraic closure of the resulting rational function field in $F(X)$ is finite, by completing to a transcendence basis of $F(X)$.

Take a projective model of $M$ and the induced rational fibration with geometrically integral general fibre. Let $T$ be the normalization of the closure in the Chow variety of the cycles of the general fibre closures, of dimension $l$ and fixed degree. Distinct general fibres give distinct cycles and this model is birational to the base in characteristic zero. The finite map $f$ sends a general fibre closure onto the corresponding next one by equivariance, dimension and irreducibility. Its degree there is $q^l$, by intersection with $L^l$.

Proper pushforward of cycles under a finite morphism is a morphism of Chow varieties \cite[Ch.~I]{kchow}. On $T$ it lands in the image of the multiplication-by-$q^l$ map on the original cycle family. This multiplication map is proper and injective on geometric points, hence finite and birational onto its image in characteristic zero. The normalization of that image is $T$. Thus pushforward lifts to a surjective endomorphism $g:T\to T$. By \cite[Thm.~1.3]{mz}, $g$ is polarized.

Write $\pi:X\dashrightarrow T$ for this rational factor. The closed graph maps onto itself under the finite map $f\times g$. Over a point where $\pi$ is defined there is exactly one graph value. Conversely a singleton fibre implies regularity by properness and normality. The image of any positive-dimensional fibre has positive dimension since $g$ is finite. Thus the indeterminacy locus maps into itself. It is also backward invariant. Indeed $f\times1_T$ is a finite dominant map to the normal variety $X\times T$, hence open by going down. Inverse image under this open map commutes with taking closure. Thus the possible values of $\pi f$ at $z$ fill the graph fibre of $\pi$ at $f(z)$. The graph of $g\pi$ has a single value at every regular point of $\pi$.

These fixed facts hold on the representing fibres. Take the generic point of Lemma~\ref{gen} over a field containing the factor data. Its image is therefore represented by preperiodic points. Their lengths must tend to infinity, since a fixed repetition would force equality of two distinct iterates of $g$ at its generic point. This contradicts minimality.
\end{proof}

\pg
\section{Height estimates for families}\label{sec:heights}
We record the uniformity needed when the number of points or the iterate changes. Let $H_i\ge1$ tend to infinity along the ultrafilter. For points of height $O(H_i)$ define
\[
                  \starh(y)=\lim_{\UU} h(y_i)/H_i .
\]
Use the same convention for weights and divisor heights. Constants in ordinary estimates may depend on fixed varieties or rational maps. After division by $H_i$, additive constants disappear. The elements of $F$ of height $o(H_i)$ form an algebraically closed subfield $C$. Closure under field operations follows from height inequalities, and roots of fixed-degree polynomials have height bounded by the coefficient height plus a degree-dependent constant.

\subsection{Specializing the height input}
Suppose $b$ is a generic point over $\Ov$ of a fixed smooth parameter variety $S$ with projective height $O(H_i)$ on its representatives. Work over a fixed number field of definition, enlarged as needed. Suppose the data evaluated on a fibre are defined over fields of degree bounded by $r$ and root discriminant term $O(H_i)$. A sufficient condition is generation by a fixed number of coordinates of height $O(H_i)$. To see this, multiply each generator by the leading coefficient of its primitive integral minimal polynomial to obtain an integer of height $O_r(H_i)$. Monomials of total degree at most $r-1$ in the new generators span the field. Indeed, once successive degree spans agree, that span is stable under every generator. Select an integral vector-space basis among the monomials. Its discriminant is a multiple of the field discriminant and the embedding determinant gives the asserted bound.

Let $Y$ be a fixed smooth projective model of a family over $S$ with a divisor $E$ as in~\eqref{eq:V}. If $y$ is generic over $\Ov$ in $Y$ and $h_A(y_i)=O(H_i)$, division of~\eqref{eq:V} by $H_i$ followed by $\epsilon\downarrow0$ gives
\[
             \starh_{K_Y+E}(y)\le \rho_*+ N^{(1)}_*(E,y).
\]
Here the right side is computed in the actual field of definition of the point. In particular, if reductions into $E$ are supported over rational primes of total logarithmic weight $\le cH_i+o(H_i)$, the last term is at most $c$. Passing from a set of primes of a field of degree at most $r$ to the rational primes below costs a factor at most $r$.

For a point avoiding a given exceptional set but not generic in $Y$, we instead fix $\epsilon$ first. If $h_A(y_i)\le c_Y H_i+O(1)$ on the chosen open, choose $\epsilon c_Y\le1$. The upper bound for $\starh_{K_Y+E}$ then increases by at most one. This order of choices allows the embedding and $c_Y$ to depend on a tuple length. We use this observation twice below.

\pg
\section{Excluding an Albanese factor}\label{sec:alb}
We claim that the Albanese variety of a resolution of $X$ is zero. If it has dimension $g>0$, the rational Albanese map is dominant and the induced endomorphism is polarized by \cite[Cor.~1.4]{mz}. By the graph argument in Lemma~\ref{factor}, images of the generic orbit are represented by preperiodic points. Write the induced map as a translation followed by an isogeny $u$. After translating the origin by a fixed point we may use $u$ alone. Indeed $1-u$ has finite kernel by polarization, hence is surjective. A preperiodic point for $u$ is torsion, since every $u^a-u^b$ for $a<b$ is an isogeny, again by polarization. All these assertions hold on a common parameter open. The translated image orbit is Zariski dense by Lemma~\ref{dense}.

Choose a polarization of fixed type and a sufficiently high fixed neat full level, passing to bounded extensions. This is possible by adjoining the coordinates of a fixed torsion level. Use the resulting point $b$ of the fine Siegel moduli space. Over a fixed number field the universal abelian scheme, the minimal compactification and the Hodge determinant $\lambda$ are available, with $\lambda^s$ very ample on the minimal compactification for a fixed sufficiently divisible $s$ \cite{fc,mum}. Work on the geometric locus of $b$, and put $H_i=1+h_{\lambda^s}(b_i)$.

After shrinking the locus, the heights of \emph{all} torsion points of the fibres, in a fixed relative embedding, are $O(H_i)$. Here is one verification. Use a symmetric relatively ample bundle, obtained by tensoring an ample bundle with its pullback by inversion, and take a sufficiently high power. On the generic fibre multiplication by two pulls it back to its fourth power. Trivializing the base twist on an open, represent this map by quartics. Homogeneous Nullstellensatz identities modulo the fibre ideal express large pure powers of the coordinates in the ideal of the representing forms. Evaluation of these identities and of the forms gives
\[
                        |h([2]P)-4h(P)|\le c(1+h_{\lambda^s}(b_i)).
\]
Indeed all coefficients are fixed rational functions of the base point on finitely many charts. The lower estimate follows by taking local maxima in the identities, summing and cancelling the excess powers. The maximum height on a finite doubling orbit gives the claim.

All standard iterates in the image are defined on each fibre over one common field of bounded degree, obtained from the initial point and fixed map and level data. If $H_i$ were bounded, Northcott finiteness would contradict density. Thus $H_i$ tends to infinity. For the discriminant estimate on any tuple we can use the field generated by $b_i$ and a sublist of its point coordinates. At most $\lfloor\log_2 r\rfloor$ degree-increasing adjunctions suffice when the common degree bound is $r$. Section~\ref{sec:heights} gives $\rho=O(H_i)$ independently of the tuple length.

\pg
\subsection{The Hodge contribution from a fibre power}
Resolve the closure of the parameter locus in a smooth toroidal compactification, taking the closure of its graph over the minimal compactification. Write $S$ for the resulting smooth projective base, $D$ for a simple normal crossings boundary, and $S^\circ=S\setminus D$ for the open carrying the abelian scheme. We shrink the open and resolve the boundary as needed. Its generic point is still $b$. Heights on $S$ are $O(H_i)$ there by rational evaluation. The extension of $\lambda^s$ is pulled back from the minimal compactification.

For each $l\ge1$ let $p:Y_l\to S$ be a smooth projective compactification of the $l$th fibre power, unchanged over $S^\circ$, with reduced simple normal crossings boundary $E_l$ over $D$. We claim that
\begin{equation}\label{hodge}
      s(K_{Y_l}+E_l)-p^*\big(s(K_S+D)+l\lambda^s\big)
\end{equation}
in additive line bundle notation has an effective representative supported on the boundary. On the interior the identification is given by the base volume form and translation-invariant relative volume forms. We justify the extension since it is important that no negative error proportional to $l$ occurs.

Over $\C$ use a local frame of $s(K_S+D)$ and a local frame of $\lambda^s$. The latter has Hodge norm of at most polynomial growth in the logarithms of the boundary coordinates by the good metric theorem for automorphic bundles \cite{mum}. This bound persists on $S$ since the local boundary equations pull back to units times monomials. The fibre integral of the absolute $2/s$ power of the resulting pluricanonical form is a constant times the base logarithmic volume density times the $2l/s$ power of the Hodge norm. This follows by integration of an invariant top form on each abelian fibre, which defines its squared Hodge norm. Multiplication by $|t_1\cdots t_j|^\delta$ makes the integral locally finite for every $\delta>0$, where $t_1\cdots t_j=0$ defines $D$. A pole of order greater than $s$ at a general point of any boundary component upstairs would still give a divergent integral for sufficiently small $\delta$, by one-variable integration transverse to that component. This proves~\eqref{hodge}.

On a tuple of image points lifting $b$, the lower bound is therefore
\[
           \starh_{K_{Y_l}+E_l}\ \ge\ l/s-O(1),
\]
with a fixed base error. In contrast, contacts with $E_l$ occur only above contacts of $b$ with $D$, of weight $O(H_i)$ independently of $l$. The fixed-accuracy version of~\eqref{eq:V} in Section~\ref{sec:heights} gives an upper bound independent of $l$. Indeed the projective height on $Y_l$ is $O_l(H_i)$ by the torsion estimate and rational evaluation, and we can avoid the exceptional set and all chart exclusions because products of the dense image orbit are dense in the fibre over the generic base point. Choosing $l$ large gives a contradiction.

\pg
\section{Finitely many inverse ramification components}
Let $\mathcal R$ be the set of geometric prime divisors occurring in $(f^j)^*R_f$ for $j\ge0$. Ramification here is defined at codimension-one points of the normal variety. Suppose first that $\mathcal R$ is finite, and let $D$ be its reduced union. The inverse images of its components are supported in $D$. Since distinct components have disjoint sets of divisorial preimages and each has a preimage, they are permuted. By openness of $f$, $f^{-1}D=D$ as sets. This also covers $D=\varnothing$.

Put $U=X_{\rm reg}\setminus D$. Purity of the branch locus over the smooth target \cite{purity} makes $f^{-1}U\to U$ finite \'etale. In particular $f^{-1}U$ is smooth and is obtained from $U$ by removing a closed subset of codimension at least two.

\begin{lemma}
The variety $U$ is special in the sense required by (J).
\end{lemma}
\begin{proof}
Work over $\C$ and take a smooth compactification with normal crossings boundary. If a rank-one subsheaf as in (J) had positive Iitaka dimension, some power would have two sections with nonconstant ratio. By the inclusion into tensor powers of logarithmic differentials, these yield tensors regular on $U$ and logarithmic at the generic points of $D$ on $X$. Indeed one can take a resolution that is unchanged where $(X,D)$ is smooth with normal crossings.

Pull the tensors back by every $f^j$. They remain in the same fixed space of sections on $X$ of the reflexive extension of the tensor bundle of logarithmic forms. This follows at codimension one by pulling back logarithmic parameters, and reflexivity suffices elsewhere. This space is finite dimensional. The pole degrees of ratios of proportional nonzero tensors in it are bounded. In a fixed rational frame their entries belong to finitely many finite-dimensional spaces of rational functions with fixed pole bounds, so also their zero degrees are bounded. But the ratio after pullback has pole degree multiplied by $q^j$. This contradiction proves the assertion.
\end{proof}

Removal of complex codimension at least two from a smooth variety does not change its fundamental group, by transversality. Thus $\Gamma=\pi_1(U)$ admits an injection into itself of index $q^n>1$. It is infinite, finitely generated and, by (J), virtually nilpotent. Choose a fully invariant finite-index nilpotent subgroup by intersecting the kernels of all maps to groups of order at most the index of the core of a nilpotent finite-index subgroup. There are finitely many such kernels, and the intersection lies in the core. This subgroup has positive first Betti number, since a finitely generated nilpotent group with finite abelianization is finite by its lower central series.

\pg
\subsection{The lifted dynamics}
Let $U'\to U$ be the connected finite \'etale cover corresponding to this subgroup, algebraic by Riemann existence \cite{sga}. Normalize $X$ in its function field to get $p:X'\to X$. The map $fp$ lifts over $p^{-1}f^{-1}U$ by full invariance and the covering criterion. Indeed this domain is obtained from $U'$ by deletion in codimension at least two, and the inclusion $f^{-1}U\subset U$ identifies fundamental groups up to base paths. The lift is algebraic, as a degree-one component of the pullback of a finite \'etale cover. It extends to $g:X'\to X'$ by normality and finiteness of $p$ (or by closing the graph in the finite pullback along $fp$). We have $pg=fp$, and $g$ is polarized by $p^*L$. All these data return to $F$ under our field identification.

This is another minimal counterexample. By Section~\ref{sec:alb} the Albanese of a smooth projective resolution of $X'$ is zero. Take a smooth projective compactification $V$ of $U'$ resolving $X'$ with simple normal crossings boundary $\bigcup B_j$. Then $H^1(V,\Q)=0$. The residue sequence \cite{deligne} gives an injection
\[
  0\longrightarrow H^1(U',\Q)\longrightarrow
     \bigoplus_j\Q[B_j]\longrightarrow H^2(V,\Q),
\]
exact at the middle term, with the last map taking cycle classes. The middle kernel is nonzero. After clearing denominators and killing integral torsion, a nonzero boundary divisor has trivial first Chern class. Since $\Pic^0(V)=0$, it is principal. Thus $U'$ has a nonconstant unit.

\subsection{The action on units}
Set $D'=p^{-1}D$ with reduced structure. The complement of $U'$ in $X'\setminus D'$ has codimension at least two. The group $\OO(U')^\times/F^\times$ injects by divisor into the lattice on the components of $D'$, by normality and projectivity. It is nonzero, free of finite rank, and stable under $g^*$ since $g^{-1}D'=D'$. In the norm given by the sum of absolute coefficients weighted by component degrees against $(p^*L)^{n-1}$, pullback scales by $q$. Distinct components have no common divisorial preimage. Consequently all eigenvalues on this lattice have modulus $q$.

A basis of units defines a nonconstant rational map to a torus, equivariant for a monomial isogeny followed by a translation. Translate by a fixed point to remove the translation, possible since $1$ is not an eigenvalue. On the open $X'\setminus D'$ all these statements spread to the representing fibres. A generic lifted orbit stays in that open. Its images are torsion since differences of distinct powers of the exponent matrix have nonzero determinant. Roots of unity of bounded degree form a finite set. This contradicts density of the lifted orbit and excludes finite $\mathcal R$.

\pg
\section{The case of infinitely many components}\label{sec:inf}
We return to the minimal counterexample $X$. Section~\ref{sec:alb} implies that its resolution has $\Pic^0=0$. Consequently $\cl(X)$ is finitely generated, since every Weil divisor class is pushed forward from the Picard group of the resolution and its N\'eron--Severi group is finitely generated.

Let $\mathcal U$ be the group modulo $F^\times$ of nonzero rational functions with divisor supported on finitely many members of $\mathcal R$. It has infinite rank, by the divisor class sequence. It is stable under $f^*$. By Lemma~\ref{factor} its representatives generate a subfield of transcendence degree $n$ over $F$. Choose multiplicatively independent representatives $u_1,\ldots,u_s$ modulo constants, with $s>n$, generating a field of transcendence degree $n$ (start with a transcendence basis from the list). Fix $a$ so that their divisors are supported on $\Supp R_{f^a}$ by the chain rule in codimension one.

The logarithmic differentials $\dl u_j$ span the rational cotangent space of $X$. Their $n$-rowed minors in a common frame define the Pl\"ucker coordinates of a rational map
\[
                        G:X\dashrightarrow\Gr(n,s).
\]
It is nonconstant. Otherwise a constant nonzero vector would annihilate these differentials. Taking residues at all prime divisors gives a linear dependence between the columns of the integer matrix of orders. Such a dependence exists over $\Q$ as well, contradicting multiplicative independence.

\subsection{Fixing the scale}
In the complete embedding by $L$, choose a projective frame of preperiodic points from the long segments on the representing fibres. This is possible by Lemma~\ref{gen}, choosing points successively outside the finitely many linear spans to avoid. Put the frames in standard position. Let $b$ consist of the Hilbert points of $X$ and of the graph of $f$ in the resulting coordinates, in fixed projective embeddings. Put $H_i=1+h(b_i)$. A bounded scale would make $b$ constant by Northcott. On a fixed system preperiodic points have bounded height and hence bounded cardinality in bounded degree, which is impossible.

Take $F_0$ to be the algebraic closure of $\Ov(b)$ inside $F$. The components of the ramification divisors are defined over $F_0$, and the $u_j$ can be chosen over $F_0$ since principality descends over algebraically closed fields. All fixed parameters in $F_0$ have height $O(H_i)$ by rational evaluation and the root height bound. Choose $x$ as in Lemma~\ref{gen} for this $F_0$. Write $x_j=f^j x$ for ordinary integers $j\ge0$.

\pg
\subsection{A bound for the union of ramification primes}\label{sec:ram}
Spread the system, the chosen functions and a finite linear projection $\pi:X\to\PP^n$ over a smooth open $S^\circ$ of a smooth projective parameter model $S$ for the required finite extension of $\Ov(b)$. Denote its generic parameter by $t$. Write $\mathcal X$ for the projective family over this open and $R$ for the closure of $\Supp R_f$. Shrink the open once so that $f$ and $\pi$ are finite on geometrically normal fibres, and all $u_j$ are regular units outside $\bigcup_{h<a}f^{-h}R$. The last assertion uses normality on the generic fibre, then spreading. All fixed data descend to a number field.

Work in the common fields $K_i$ generated by the initial point, the parameters and this fixed number field. Their degrees are bounded and $\rho(K_i)=O(H_i)$. Indeed all preperiodic points $P$ on the fibres satisfy $h(P)=O(H_i)$ uniformly. The homogeneous identities used in Section~\ref{sec:alb}, now for the forms defining $f$ modulo the ideal of $X$, give $h(fP)\ge qh(P)-O(H_i)$. Take the maximum along the finite orbit. This also applies to every $x_j$ independently of $j$.

\begin{lemma}\label{ram}
For every ordinary $m\ge1$ the union of primes of $K_i$ where some $u_j(x_h)$ fails to be a unit, $1\le j\le s$, $0\le h<m$, has limiting weight after division by $H_i$ at most a constant independent of $m$.
\end{lemma}
\begin{proof}
Put $v=m+a$. On a smooth projective resolution $Y_v$ of the total space over $S$ resolve also the map to $S\times\PP^n$ given by
\[
                      \Phi_v=(t,\pi f^v).
\]
Here the first coordinate means the structure morphism. We take a graph compactification with a map to $\mathcal X$ over $S^\circ$. The determinant of the differential gives an effective divisor
\[
            J_v\ \sim\ K_{Y_v}-p^*K_S+(n+1)(\pi f^v)^*\OO(1),
\]
where $p:Y_v\to S$. At the generic lift $y$ of $(t,x)$ the height $\starh_{J_v}(y)$ is bounded above independently of $v$. Indeed apply~\eqref{eq:V} with empty boundary, using Section~\ref{sec:heights}. The auxiliary embedding height is $O_v(H_i)$ by rational evaluation. The base term is fixed and $h(\pi f^v x)=O(H_i)$ uniformly by preperiodicity. All lifts are obtained by rational maps from the same point.

In particular the field generated by each lift over the field of definition is a subfield of $K_i$. Its root discriminant term is bounded by $\rho(K_i)$. A fixed extension needed for the parameter model can be included at the outset. No splitting field of all inverse images of an iterate enters this construction.

\pg
Over $S^\circ$ the support of $J_v$ contains the entire inverse image of
\[
                        \bigcup_{h=0}^{v-1} f^{-h}R .
\]
In fact the total space $\mathcal X$ is normal, and the map to $S^\circ\times\PP^n$ is finite. We may and do take $f$ finite on the total space. The displayed set is contained in the non-\'etale locus of that finite map. At the generic points of its divisors this follows by multiplication of ramification indices, and these divisors fill the indicated set by closure and openness of finite dominant maps between normal varieties. If $\Phi_v$ were \'etale at a point above the set, the resolution map to $\mathcal X$ would be quasi-finite there, thus locally an open immersion by Zariski's main theorem and normality. The finite map itself would be \'etale there, a contradiction.

Now spread this support inclusion over the integers away from finitely many places for this fixed $v$. At primes where $t$ stays in $S^\circ$, failure of the unit condition forces reduction into the displayed set and hence into $J_v$. The weight of these primes is at most the height of $J_v$ plus $O_v(1)$. Primes where $t$ leaves $S^\circ$ have weight $O(H_i)$ independently of $v$, since the open was fixed before choosing $v$. Division by $H_i$ proves the lemma. No sum of contact multiplicities at different times is required.
\end{proof}

\subsection{The height of the logarithmic Gauss map}
\begin{lemma}\label{gauss}
For every $\eta>0$ the set of nonnegative integers $j$ such that $\starh(G(x_j))\ge\eta$ has upper density zero. Here we use the Pl\"ucker height.
\end{lemma}
\begin{proof}
Suppose this set has positive upper density. The corresponding orbit points are dense over $F$ by Lemma~\ref{dense}. Fix $l\ge1$. On the $l$th fibre power over $S^\circ$, write $u_{ij}$ for function $u_j$ on factor $i$. Compactify and resolve the graph of all these functions as maps to $\linep$ and of the map to $S$, taking a smooth projective model $Y$ with reduced simple normal crossings divisor $E$ equal to the inverse image, with reduced structure, of
\[
    (S\setminus S^\circ)\ \text{in the base, or }
              \{0,\infty\}\ \text{in any of the function coordinates}.
\]
Only these conditions enter $E$. Additional exceptional divisors over the interior need not be counted. Write $p:Y\to S$ for the structure map.

\pg
Take a fixed nonzero rational top form $\beta$ on $S$ and an effective divisor $P$ clearing its poles. For each choice of $n$ indices $I_i$ from $\{1,\ldots,s\}$ for every factor, the forms
\[
               p^*\beta\ \wedge\
               \bigwedge_{i=1}^l\ \bigwedge_{j\in I_i}\dl u_{ij}
\]
are sections of $K_Y+E+p^*P$. Indeed a logarithmic derivative of a function whose zeroes and poles are supported on $E$ has only logarithmic poles. The base wedge kills all base terms in the remaining differentials. Hence the projective map of this list is the Segre product of the $l$ Gauss maps. Away from the common zero locus the height inequality for a linear system gives
\begin{equation}\label{seg}
       \sum_{\nu=1}^l h(G(z_\nu))\le h_{K_Y+E}(y)+h_P(t)+O_l(1),
\end{equation}
where $y$ lifts $(t,z_1,\ldots,z_l)$. The inequality follows also by blowing up the base ideal and discarding the effective fixed part.

Choose $z_\nu$ from the indicated positive-density subsequence. On the isomorphism open the auxiliary height for~\eqref{eq:V} is $O_l(H_i)$ uniformly in these choices by rational evaluation. Choose $\epsilon$ as in Section~\ref{sec:heights}, then choose the tuple avoiding the resulting fixed exceptional set and base locus. This is possible since $t$ is generic over $\Ov$ and the product of the dense subsequence is dense on its fibre. The chosen ordinary indices are now fixed. Take $m$ larger than their maximum and apply Lemma~\ref{ram}.

Contacts with $E$ are supported over the rational primes below that union or primes at which $t$ leaves the fixed open, apart from finitely many primes for the fixed construction. Thus both terms on the right of~\eqref{eq:V} other than the error are bounded on the normalized scale independently of $l$, using the common fields $K_i$. All resolutions and exceptional loci here may be taken over the same fixed number field as the family, by characteristic-zero resolution over that field and~\eqref{eq:V}. In particular the estimate has the form
\[
  l\eta \le \sum_{\nu=1}^l\starh(G(z_\nu))
           \le C_{\rm disc}+C_{\rm primes}+1+\starh_P(t).
\]
Here the first two constants bound the normalized discriminant and the weight of the entire union of rational primes, respectively. Neither depends on $l$. This is a contradiction.
\end{proof}

\subsection{Descent of the Gauss coordinates}
For $r\ge0$ write $\Psi_r=(G,Gf,\ldots,Gf^r)$. The closure of its image is defined over $C$, the field of height zero on the scale $H_i$. To see this, fix a degree in a Segre embedding and take a maximal independent list of evaluation rows of the monomials of this degree on the image. For every $\eta>0$, the list can be chosen from points $\Psi_r(x_j)$ with all component heights on the normalized scale at most $\eta$.

\pg
Indeed, the intersection of the $r+1$ required shifts has density one by Lemma~\ref{gauss}, hence gives a dense orbit subsequence. Maximal minors bound the normalized Pl\"ucker height of the row space by a constant depending on $r$ and the degree times $\eta$. The row space is independent of the chosen list, so this height is zero. Its annihilator, the degree piece of the ideal, is therefore defined over $C$, since projective coordinate ratios of height zero lie in $C$. This holds in every degree.

\section{An invariant derivation and the final contradiction}
Let $M$ be the subfield generated over $F$ by the affine coordinate ratios of all $Gf^j$, $j\ge0$. This field is stable under $f^*$ and has positive transcendence degree. Lemma~\ref{factor} gives $\trdeg_F M=n$, so $F(X)/M$ is finite separable.

Every derivation $\delta:F\to F$ vanishing on $C$ extends to a derivation $\partial$ of $F(X)$ with
\[
           \partial(Gf^j)=0\quad(j\ge0),\qquad
           \partial f^*= f^*\partial .
\]
The first equation means vanishing on affine ratios. Indeed the ideal of relations for any finite initial list is defined over $C$ by the preceding argument. Thus coefficientwise differentiation is well defined on $M$, commutes there with the shift and extends uniquely across the separable extension. For commutation on $F(X)$, both sides are derivations relative to the embedding $f^*$ and agree on $M$, so separability again gives equality.

\subsection{Elimination of poles}
We show that $\partial$ preserves the structure sheaf of $X$. At each prime divisor $A$ let $e_A$ be the least nonnegative integer for which
\[
      \partial\OO_{X,A}\subseteq t_A^{-e_A}\OO_{X,A}
\]
with $t_A$ a uniformizer. These integers are finite and vanish except at finitely many divisors, by differentiation of affine generators and the quotient rule. Put $P_\partial=\sum_A e_A A$. If $A$ maps onto $B$ with index $e(A/B)$, choose $h$ regular at $B$ attaining pole order $e_B$ when positive. Then $\partial(f^*h)=f^*(\partial h)$ gives
\[
               e_A\ge e(A/B)e_B,\qquad P_\partial\ge f^*P_\partial .
\]
Intersection with $L^{n-1}$ forces $P_\partial=0$ since $q>1$. Normality now gives regularity on every open set.

\pg
\subsection{Projective descent}
The vanishing of the Albanese of a resolution gives $H^1(X,\OO_X)=0$. Indeed the corresponding group vanishes on the resolution in characteristic zero and the pullback is injective by normality and the Leray sequence.

Let $\varepsilon^2=0$. Consider the two base changes of $X$ to $F[\varepsilon]$ along $c\mapsto c$ and $c\mapsto c+\varepsilon\delta c$. The rule $h\mapsto h+\varepsilon\partial h$ gives an isomorphism between them reducing to the identity, compatible with $f$ by commutation. Explicitly it maps sections of the second base change to the first, respecting the scalar relations, and is invertible since it is the identity modulo a square-zero ideal and both schemes are flat. The two polarizations agree under this isomorphism. They agree modulo $\varepsilon$, and the kernel of reduction on Picard groups is a quotient of $H^1(X,\OO_X)$ by the units sequence. Since the embedding uses the complete linear system, the isomorphism is induced by a projective matrix over $F[\varepsilon]$. Thus the tangent vector $\delta b$ to the Hilbert data of $X$ and its graph lies in the tangent space to the simultaneous projective orbit.

For clarity, let $W$ be the reduced locus of $b$ over $C$ and let $P$ denote the ambient projective linear group. All tangent directions to $W$ at its geometric generic point $b$ are obtained in this fashion. A derivation of $C(b)$ into $F$ extends to $F$ by choosing a transcendence basis and using separability. The action map
\[
                             P\times W\longrightarrow\overline{P W}
\]
therefore has generic differential rank $\dim(Pb)$, since the rank at $(1,b)$ is that number and translation preserves it. By generic smoothness this is the dimension of the image closure. The orbit of $b$ is consequently open in that closure after base change to $F$. It contains a $C$-point, since the $C$-points are Zariski dense even after extension. Hence some $\gamma\in P(F)$ carries $X$ and the graph of $f$ to data defined over $C$.

In these new coordinates every represented preperiodic point has height $o(H_i)$. Indeed the equations and the homogeneous identities for the lower height bound can now all be chosen over $C$ (the identities are finite algebraic choices). Taking the maximum over each finite orbit again proves the assertion. Apply this to the images of the standard frame chosen in Section~\ref{sec:inf}. The unique projective map taking the standard frame to these points is defined over $C$ by linear algebra. Thus $\gamma\in P(C)$, so $b$ itself is defined over $C$. This contradicts $H_i=1+h(b_i)\to\infty$ and completes the proposed deduction.\hfill$\square$

\pg
\section*{Status and AI disclosure}
The argument is presented for independent review. It uses the two preprint results (V) and (J) in Section~\ref{sec:inputs}. Neither those external proofs nor the deduction here have been independently certified in this work. The main points requiring review are the Hodge extension in Section~5.1, the support estimate in Lemma~7.1 and the descent in Section~8. Astra 6.3 in OpenAI Codex developed the proposed argument and drafted this manuscript.
\phantomsection

\end{document}